\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{%
  \usepackage{newtxtext,newtxmath}%
}{%
  \usepackage{txfonts}% Existing Times-family fallback; see README.
}
\usepackage{microtype}
\usepackage{balance}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Exact support frontiers for KMS-symmetric Ising Gibbs samplers},pdfauthor={Mark Gladden},pdfsubject={C155 / CXS61-10b}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\gap}{gap}
\DeclareMathOperator{\sech}{sech}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Id}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\newcommand{\Srange}{\mathcal S}
\newcommand{\T}{\mathcal T}
\newcommand{\J}{\mathcal J}
\newcommand{\Lgen}{\mathcal L}
\newcommand{\Diss}{\mathcal D}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\title{Exact support frontiers for\\KMS-symmetric Ising Gibbs samplers}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We determine the exact interval support required of dissipative jumps in strict Kubo--Martin--Schwinger (KMS) symmetric Gibbs samplers for connected open transverse-field Ising chains. With an unrestricted engineered coherent term, nonzero fields and bonds, and finite nonzero inverse temperature, the minimum maximum jump range is $\lfloor N/2\rfloor+1$. This lower bound permits arbitrary complex nonlinear spin jumps and is attained by a primitive one-jump sampler. More generally, an interval-$r$ nonscalar jump in a range-$R$ representation must satisfy $r+R\ge N+1$; thermally exchanged pairs attain this frontier. The proof combines positivity of the canonical noise covariance with physical spin-support rules and total nonsingularity of imaginary-time transport. At the optimal range on odd chains, the same argument reduces arbitrary noise to quadratic even and linear boundary odd components. It gives a finite feasibility formulation and an $O(\nu/N)$ gap ceiling at fixed total centered noise strength $\nu$, fixed temperature, and couplings uniformly bounded above and away from zero. An exact three-spin example shows how requiring the coherent term to be local changes feasibility. These are strict-support and primitive-existence results; quantitative tail control and efficient mixing require separate analysis.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
An exact Gibbs state is a global object, even when its Hamiltonian contains only nearest-neighbor interactions. How much of a spin chain must an individual dissipative operation touch if the complete dynamics is exactly thermally reversible? The distinction between a small tail and a strictly absent tail is central to this question. We study exact interval support, without assuming that the jump operators are linear, Gaussian, individually reversible, or confined to a prescribed boundary contact.

Johnson, Ticozzi, and Viola already identified growing neighborhoods as an obstacle to frustration-free quasi-local stabilization of transverse-Ising Gibbs states. Their Section~5.4.2 analyzes small chains and explicitly raises the possibility of extensive neighborhood size~\cite{johnson2016}. That work supplies the closest same-model motivation. Here locality constrains each jump, while KMS symmetry constrains the complete generator and its coherent correction may be global. Their neighborhood-wise frustration-free condition and our whole-generator KMS condition define different admissible classes. In particular, the jump-support optimum below is not a classification of frustration-free local Liouvillians.

The structural basis is due to Fagnola and Umanit\`a: thermal reversal preserves the canonical noise space of a detailed-balance generator~\cite{fagnola2010}. Ding, Li, and Lin give an explicit modern formulation of this structure, coherent completion, and finite-jump Gibbs samplers, including single-jump constructions~\cite{ding2025}. We use these results directly. Our construction is a support-constrained application of this machinery; the general possibility of a single jump and the coherent completion formula are established results.

Exact Gibbs samplers with filtered, quasi-local operations provide a complementary setting~\cite{chen2025,chen_nature2025,ding2025}. Their spatial tails can be small while remaining nonzero. The published construction of Chen and coauthors explicitly notes that spatial truncation can break exact detailed balance~\cite[Methods, after Eq.~(21)]{chen_nature2025}. Hahn and coauthors implement truncated samplers with local circuits and control the resulting approximation error at high temperature~\cite{hahn2026}. This motivates the strict question here: which interval supports permit \emph{exact} KMS symmetry for the original target? A strict-support obstruction alone gives no lower bound on tail weight.

Boundary-driven stationarity obstructions involve a different control assumption~\cite{carlen2025}: the coherent operator there is prescribed by the physical Hamiltonian, whereas $G$ here is engineered. We distinguish both settings from the joint jump/coherent locality imposed in our finite example.

We first prove a support inequality for imaginary-time conjugation of a single interval algebra. It applies to every member of a local jump representation through positivity of the canonical covariance. Exponential interpolation then produces support-matched, cyclic jumps and proves attainment. The same support argument bounds the Clifford degree of all admissible noise at the sharp range on odd chains. This yields a complete reduced feasibility problem and a rate ceiling under an explicit normalization. Finally, an exactly solvable three-spin example distinguishes jump locality from locality of the entire engineered generator.

\section{Model, locality, and main results}\label{sec:model}
Consider $N\ge3$ qubits on an open path, with
\begin{equation}\label{eq:ising}
 H=\sum_{j=1}^N g_j Z_j+\sum_{j=1}^{N-1}J_j X_jX_{j+1},
 \qquad g_j,J_j\in\R\setminus\{0\}.
\end{equation}
The target is $\rho=e^{-\beta H}/\Tr(e^{-\beta H})$, with $0<|\beta|<\infty$. Negative inverse temperatures are well-defined in this finite-dimensional setting. The chain may be uniform or inhomogeneous, and either sign of every nonzero coupling is allowed.

For an interval $I\subseteq\{1,\ldots,N\}$, let $\A_I$ be its full tensor-product operator algebra, extended by the identity on the complement. Put
\begin{equation}\label{eq:localspace}
 \Srange_R=\sum_{I:\,|I|\le R}\A_I.
\end{equation}
An individual jump has range at most $R$ if it lies in one such $\A_I$. Range is the length of its smallest interval hull, not the number of nonidentity tensor factors. For example, $X_1+X_N$ lies in $\Srange_1$ but has full-chain hull as a single jump. Its dissipator contains cross terms; it is not the sum of the two one-site dissipators. Thus membership in $\Srange_R$ alone does not make an operator an allowed interval-$R$ jump. A coherent operator of range at most $R_c$ is a Hermitian element of $\Srange_{R_c}$, so it may be a sum of local terms.

We use Heisenberg generators
\begin{equation}\label{eq:gksl}
\begin{split}
 \Lgen(X)&=i[G,X]+\sum_\alpha\Diss_{L_\alpha}(X),\\
 \Diss_L(X)&=L^\dagger XL-\tfrac12\{L^\dagger L,X\},
 \qquad G=G^\dagger.
\end{split}
\end{equation}
The number of jumps is unrestricted; in finite dimension a finite-strength noise covariance admits a finite decomposition. \emph{Strict KMS symmetry} means self-adjointness of $\Lgen$ for
\begin{equation}\label{eq:kms}
 \ip{X}{Y}_\rho=\Tr(X^\dagger\rho^{1/2}Y\rho^{1/2}).
\end{equation}
It implies Gibbs stationarity because $\Lgen(\Id)=0$. We do not replace it by stationarity alone or by detailed balance modulo an additional Hamiltonian derivation. The engineered $G$ and the target $H$ are distinct: $G$ is not prescribed to equal or commute with $H$.

A sampler is called primitive here when its semigroup converges from every initial state to its unique faithful stationary state. The constructions below establish this property for each finite chain; they do not supply a uniform lower bound on the gap.

\begin{theorem}[Exact jump-support frontier]\label{thm:frontier}
For \eqref{eq:ising} and $0<|\beta|<\infty$, with unrestricted $G$:
\begin{enumerate}
\item The minimum maximum jump range of a primitive strict-KMS sampler is
\begin{equation}\label{eq:rstar}
 R_* = \lfloor N/2\rfloor+1.
\end{equation}
One jump of exact range $R_*$ suffices.
\item In any strict-KMS generator admitting interval-$R$ jumps, every nonscalar jump has hull length
\begin{equation}\label{eq:asymmetric}
 r\ge N+1-R.
\end{equation}
For $R=N$ this is the trivial bound $r\ge1$.
\item For each $R_*\le R\le N$, a primitive sampler attains \eqref{eq:asymmetric} with two thermally exchanged jumps of exact prefix ranges $r=N+1-R$ and $R$. When $r<R$, canonical noise rank two is minimal for attaining this unbalanced frontier. At the balanced odd-chain endpoint, rank one suffices.
\end{enumerate}
\end{theorem}

The lower statement permits complex coefficients, nonlinear and parity-mixed jumps, overlapping intervals, arbitrary jump counts, and cancellation among different neighborhoods. The theorem concerns the existence of local representations and the members of each such representation, rather than a particular canonical basis obtained by mixing jumps.

For example, on seven spins the admissible pairs of maximum range and smallest possible nontrivial range are $(4,4)$, $(5,3)$, $(6,2)$, and $(7,1)$. The mixed-range constructions may have a coherent correction spanning the entire chain. Section~\ref{sec:joint} imposes an additional coherent-range constraint in a finite example.

\paragraph{Interpretation and proof route.}
The support frontier depends on exact nonvanishing, so it persists even when a nonzero temperature or coupling is small. It does not assert a uniform cost in tail weight. The proof has three steps. KMS symmetry first constrains the positive covariance of the \emph{whole} noise space (Section~\ref{sec:support}). Physical spin support then bounds each individual local jump by an exterior-algebra screen. Finally, polynomial interpolation constructs jumps that attain the bound, and a modular fixed-algebra argument proves their primitivity (Section~\ref{sec:construction}). Figure~\ref{fig:frontier} illustrates the attaining supports.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/support_frontier.pdf}
\caption{Attaining supports on seven spins. The balanced construction has one self-reversed jump with hull $[1,4]$; an unequal pair has hulls $[1,3]$ and $[1,5]$ and is exchanged by $\J$. Bars denote exact interval hulls, not coefficient magnitudes. The coherent term is unrestricted. These are attaining constructions; in the general lower-bound argument a reversed jump need only lie in the full noise span.}\label{fig:frontier}
\end{figure}

\section{Thermal reversal and spin support}\label{sec:support}
Define the linear imaginary-time transport and the antilinear reversal
\begin{equation}\label{eq:thermal}
 \T(A)=\rho^{1/2}A\rho^{-1/2},\qquad
 \J(A)=\T(A^\dagger).
\end{equation}
The map $\J$ is an involution. Its action on local \emph{spin} operators, including odd operators with Jordan--Wigner strings, is the main issue.

\subsection{The canonical positive covariance}
Let $d=2^N$ and $\tau(X)=\Tr(X)/d$. Center each jump as $A_\alpha=L_\alpha-\tau(L_\alpha)\Id$. This retains its interval. The change in the coherent term is local on the same interval, since
\begin{equation}\label{eq:center}
 \Diss_{A+c\Id}(X)=\Diss_A(X)+i[\delta G,X],\quad
 \delta G=\tfrac i2(\overline c A-cA^\dagger).
\end{equation}
It therefore preserves an unrestricted $G$ or a common-range constraint. A smaller separately prescribed coherent range requires additional care.

On the traceless operator space, with its normalized Hilbert--Schmidt inner product, the canonical covariance is
\begin{equation}\label{eq:covariance}
 Q=\sum_\alpha\ket{A_\alpha}\bra{A_\alpha}\succeq0.
\end{equation}
This covariance is representation independent with the following explicit convention. Let $|\Omega\rangle=d^{-1/2}\sum_j|j\rangle\otimes|j\rangle$, identify $|A\rangle=(A\otimes\Id)|\Omega\rangle$, and let $P_0=\Id-|\Omega\rangle\langle\Omega|$. For $C(\Phi)=(\Phi\otimes\operatorname{id})(|\Omega\rangle\langle\Omega|)$ and the Schr\"odinger adjoint,
\begin{equation}\label{eq:canonicalchoi}
 P_0C(\Lgen_*)P_0
 =\sum_\alpha|A_\alpha\rangle\langle A_\alpha|=Q.
\end{equation}
Every drift term has a vectorized identity on one side and vanishes under this double compression. Thus ordinary-trace centering gives a canonical covariance directly, without requiring a state-centered special representation.

The completely positive part of the KMS adjoint has jumps $\J(A_\alpha)$, and ordinary trace zero is preserved by $\J$. The same compression therefore gives, under strict KMS symmetry,
\begin{equation}\label{eq:covkms}
 Q=\sum_\alpha\ket{\J(A_\alpha)}\bra{\J(A_\alpha)}.
\end{equation}
This is the finite-dimensional covariance form of the established noise-reversal condition~\cite[Theorem~18]{fagnola2010}\cite[Theorem~10]{ding2025}.

If $x$ is orthogonal to all original jumps, then
\[
 0=\langle x,Qx\rangle
   =\sum_\alpha|\langle x,\J(A_\alpha)\rangle|^2.
\]
Every term is nonnegative, so each reversed jump lies in the original noise span. Consequently any interval-$R$ representation satisfies
\begin{equation}\label{eq:individualscreen}
 A_\alpha\in\A_{I_\alpha}\cap\J^{-1}(\Srange_R).
\end{equation}
The argument uses the whole covariance; it imposes no neighborhood-wise detailed balance. The distinction between the single input algebra $\A_{I_\alpha}$ and the sum $\Srange_R$ is necessary: when $R\ge2$, $H\in\Srange_R$ is fixed by $\T$.

\subsection{Majoranas and total nonsingularity}
Use the Jordan--Wigner convention
\begin{equation}\label{eq:majoranas}
 \gamma_{2j-1}=Z_1\cdots Z_{j-1}X_j,\qquad
 \gamma_{2j}=Z_1\cdots Z_{j-1}Y_j.
\end{equation}
Put $M=2N$, $a_{2j-1}=g_j$, and $a_{2j}=J_j$. Let $\mathsf A$ be the real skew tridiagonal matrix with $\mathsf A_{\ell,\ell+1}=a_\ell$, and let $B=i\mathsf A$. Then
\begin{equation}\label{eq:oneparticle}
\begin{split}
 H&=-i\sum_{\ell=1}^{M-1}a_\ell\gamma_\ell\gamma_{\ell+1},\\
 O(v)&=\sum_{\ell=1}^{M}v_\ell\gamma_\ell,\\
 [H,O(v)]&=O(-2Bv),\qquad
 \T(O(v))=O(Fv),\quad F=e^{\beta B}.
\end{split}
\end{equation}
The signs and factor of two fix the energy convention throughout the paper. The standard Ising-to-fermion representation is reviewed in Ref.~\cite{mbeng2024}.

A diagonal phase and sign gauge takes $\beta B$ to a real irreducible Jacobi matrix with positive off-diagonal entries. Its exponential is strictly totally positive~\cite{schwarz1970}. One direct explanation uses additive compound matrices: in each exterior degree, the Jacobi generator is irreducible and Metzler on the ordered particle configurations. Its exponential has positive entries, which are the corresponding minors of the original exponential. Undoing diagonal gauges changes phases but not whether a minor vanishes. Thus every square minor of $F$ is nonzero, for either sign of $\beta$ and the couplings.

In particular, if $U$ is a coordinate space of dimension $s$, then
\begin{equation}\label{eq:uncertainty}
 0\ne v\in FU\quad\Longrightarrow\quad
 |\supp v|\ge M-s+1.
\end{equation}
Otherwise $s$ zero output coordinates would give a nonsingular $s\times s$ minor annihilating the input coefficients. Also, $e_1\notin F U_b$ for $b<N$, and $Fe_1\notin U_R$ for $R<N$, where $U_s=\spanop\{e_1,\ldots,e_{2s}\}$.

Physical support and Clifford degree must be distinguished. For example,
\[
 \gamma_3=Z_1X_2,\qquad X_2=-i\gamma_1\gamma_2\gamma_3.
\]
More generally, $X_j=(-i)^{j-1}\gamma_1\cdots\gamma_{2j-1}$: even a one-site spin operator can have high degree in the left Jordan--Wigner convention. The lower bound below therefore cannot be obtained by restricting jumps to linear Majoranas.

The Clifford expansion into products of distinct Majoranas is a basis of the full spin algebra. Thermal transport preserves degree and acts in degree $k$ as $\bigwedge^k F$. This follows from complex orthogonality, $F^{\mathsf T}F=I$, and the Clifford relations. It is a statement about the target Hamiltonian's action on \emph{all} operators, not a restriction on the degree of the jumps.

\subsection{The support lemma}
\begin{lemma}[Physical support screen]\label{lem:screen}
Let $I=[a,b]$ have length $r\le R<N$, and put $\delta=2(r+R-N)$.
\begin{enumerate}
\item Every nonscalar even Clifford degree $k$ in $\A_I\cap\T^{-1}(\Srange_R)$ obeys $k\le\delta$.
\item If $I$ contains neither endpoint, its odd part in this intersection is zero.
\item For $I=[1,r]$, the degree-$k$ odd part is
\begin{equation}\label{eq:oddintersect}
 \bigwedge^k(U_r\cap F^{-1}U_R),
\end{equation}
with dimension $\binom{\max(0,\delta)}{k}$. The right endpoint obeys the reflected statement in its own Jordan--Wigner convention.
\end{enumerate}
In particular, if $r+R\le N$,
\begin{equation}\label{eq:scalarscreen}
 \A_I\cap\T^{-1}(\Srange_R)=\C\Id.
\end{equation}
The same vanishing statement holds with $\J$ in place of $\T$.
\end{lemma}

\begin{proof}
An even Majorana monomial has physical interval hull between its first and last occupied sites. An odd monomial supported on $[a,b]$ contains every Majorana coordinate before site $a$, contains none after site $b$, and has an odd subset within the interval. Both rules follow directly from the Pauli strings in \eqref{eq:majoranas}. The interval algebras and $\Srange_R$ are spanned by subsets of this monomial basis, so each Clifford degree can be treated separately.

For the even claim, let $w\in\bigwedge^k(FU_I)$ have only output monomials of hull at most $R$, where $U_I=\spanop\{e_{2a-1},\ldots,e_{2b}\}$ has dimension $2r$. Eliminate its coefficients successively by their smallest occupied coordinate $j$. Assume all coefficients using a coordinate below $j$ vanish. Contract on any $k-1$ coordinates including $j$. Contraction by coordinate covectors preserves the exterior algebra of a subspace, so the resulting vector $y$ belongs to $FU_I$. The smallest occupied site is $\lceil j/2\rceil$; any remaining coordinate must lie in the $R$-site window starting there. Earlier coordinates vanish by induction, and the $k-1$ contracted coordinates vanish by antisymmetry. Hence a nonzero $y$ would satisfy both
\[
 M-2r+1\ \le\ |\supp y|\ \le\ 2R-k+1.
\]
The left inequality is \eqref{eq:uncertainty}; the right is physical locality. For $k>2(r+R-N)$ this is impossible. Every coefficient containing $j$ vanishes, completing the induction.

For the odd claim, first suppose $b<N$. An input degree-$k$ vector lies in $\bigwedge^kU_b$, and its output $w$ lies in $\bigwedge^k(FU_b)$. If an allowed odd output monomial contains $j>2R$, it must also contain coordinate $1$: a spin interval of length $R$ ending that far to the right starts after the left endpoint and forces the occupied prefix. Thus the contraction $y=\iota_jw$ satisfies $e_1\wedge y=0$. But $e_1\notin FU_b$, and wedge multiplication by a vector outside a subspace is injective on its exterior algebra. Hence $y=0$, for every $j>2R$, and $w\in\bigwedge^kU_R$.

If $a>1$, the input has $e_1$ as a wedge factor. Thus $Fe_1\wedge w=0$, while $Fe_1\notin U_R$, forcing $w=0$. If $a=1$, use
\[
 \bigwedge^k V\cap\bigwedge^k W
 =\bigwedge^k(V\cap W)
\]
to obtain \eqref{eq:oddintersect}. The converse follows because both input and output are then supported in their stated prefixes. The tail submatrix of $F$ has maximal rank, giving
\[
 \dim(U_r\cap F^{-1}U_R)=\max(0,2r+2R-M).
\]
Physical reflection proves the right-boundary claim; it does not assume a reflection symmetry of the couplings. The right odd degree $k$ corresponds, up to phases, to degree $M-k$ in the original left coordinates. When $r+R\le N$, all nonscalar even and odd parts vanish. Taking adjoints preserves both local spaces, so the statement also holds for $\J$.
\end{proof}

Applying \eqref{eq:scalarscreen} to \eqref{eq:individualscreen} proves the lower support frontier. In particular, if $N\ge2R$, all centered jumps vanish. A purely coherent generator has purely imaginary superoperator spectrum, whereas strict KMS self-adjointness gives real spectrum; it is therefore zero. This establishes the lower bound in \eqref{eq:rstar}. With detailed balance modulo a commuting Hamiltonian derivation, only the dissipative conclusion would remain.

\section{Attaining the support frontier}\label{sec:construction}
The lower bound applies to arbitrary spin noise. To attain it, linear Majorana jumps suffice. Their support is enforced by finite polynomial degree, and primitivity is proved separately from KMS symmetry.

\subsection{A classical interpolation fact}
The Hermitian matrix $B$ in \eqref{eq:oneparticle} is unitarily equivalent to an irreducible Jacobi matrix. Its eigenvalues are simple, and every eigenvector has nonzero first coordinate: a zero first coordinate propagates to zero along the tridiagonal recurrence. The alternating diagonal involution anticommutes with $B$, and its determinant is nonzero because all fields are nonzero. Write
\begin{equation}\label{eq:spectrum}
 \operatorname{spec}B=\{-\epsilon_N,\ldots,-\epsilon_1,
 \epsilon_1,\ldots,\epsilon_N\},\quad
 0<\epsilon_1<\cdots<\epsilon_N.
\end{equation}
The endpoint $e_1$ is cyclic. No nondegeneracy of the many-body energies is needed.

We use elementary exponential-polynomial zero counting, within the classical theory of rational interpolation of the exponential~\cite{baratchart1995}. If $a,b$ are real polynomials of degree at most $u,v$ and $\beta\ne0$, a nonzero function $e^{\beta x}a(x)-b(x)$ has at most $u+v+1$ distinct real zeros. Differentiate $v+1$ times: the remaining expression is $e^{\beta x}(D+\beta)^{v+1}a(x)$, whose polynomial factor has degree at most $u$. Repeated Rolle's theorem gives the bound. If one polynomial vanishes identically, the corresponding polynomial zero bound suffices. This also proves full rank of the associated real interpolation matrices at distinct nodes.

\subsection{One jump at the minimum maximum range}\label{sec:onejump}
There is a unique real monic degree-$N$ polynomial $p$ satisfying
\begin{equation}\label{eq:balancedinterp}
 p(-\epsilon_j)=e^{-\beta\epsilon_j}p(\epsilon_j),
 \qquad j=1,\ldots,N.
\end{equation}
Indeed, a nonzero homogeneous solution $q$ of degree at most $N-1$ would make $e^{-\beta x}q(x)-q(-x)$ vanish at all $2N$ spectral nodes and at zero. The zero bound forbids this. The $N\times N$ linear system for the lower coefficients of the monic $p$ is therefore invertible.

The polynomial $p$ is nonzero at every spectral node. A zero at $\epsilon_j$ forces one at $-\epsilon_j$. After factoring $x^2-\epsilon_j^2$, a degree-$N-2$ polynomial would obey the same relation on $N-1$ positive nodes, contradicting the same zero count. For $N=1$ the claim follows directly from the degree; our main theorem uses $N\ge3$.

Define
\begin{equation}\label{eq:onejump}
 v=p(B)e_1,\qquad L=O(v).
\end{equation}
Tridiagonal Krylov support gives $v_\ell=0$ for $\ell>N+1$, while
\begin{equation}\label{eq:terminal}
 v_{N+1}=(-i)^N\prod_{\ell=1}^N a_\ell\ne0.
\end{equation}
Consequently $L$ has exact physical prefix range $\lceil(N+1)/2\rceil=R_*$. Distinct Pauli strings cannot cancel its final nonzero site. Since $\overline B=-B$, the spectral identity in \eqref{eq:balancedinterp} gives
\begin{equation}\label{eq:jfixed}
 e^{\beta B}p(-B)=p(B),\qquad \J(L)=L.
\end{equation}
Moreover $v$ is cyclic for $B$, because $e_1$ has nonzero overlap with every eigenvector and $p$ has no spectral zeros.

\subsection{Unequal ranges and exchanged jumps}\label{sec:pair}
Fix $r+R=N+1$, with $1\le r\le R\le N$. Set $m=2r-1$ and $n=2R-1$, so $m+n=2N$. Seek real polynomials $q,p$ with $\deg q\le m$ and $\deg p\le n$ such that
\begin{equation}\label{eq:pairinterp}
 p(\lambda)=e^{\beta\lambda}q(-\lambda)
 \quad (\lambda\in\operatorname{spec}B).
\end{equation}
The coefficient space has dimension $2N+2$. Reducing both degree bounds by one gives a square $2N$-dimensional interpolation problem, invertible by the preceding zero count. Thus the solution space $\mathcal K$ of \eqref{eq:pairinterp} has dimension exactly two.

The requirements of nonzero terminal coefficients and nonzero spectral multipliers can be met simultaneously. The vanishing of either leading coefficient imposes a proper one-dimensional subspace of $\mathcal K$, because the corresponding reduced-degree evaluation matrix still has full row rank. If $q(\lambda_0)=0$, then $q(-x)$ and $p(x)$ share the factor $x+\lambda_0$. Dividing it out leaves degree bounds $m-1,n-1$ and $2N-1$ interpolation conditions. These rows are independent, since they can be completed to an invertible $2N$-node system. Hence this spectral-zero condition also defines a proper line.

There are at most $2N+2$ forbidden lines. Given any real basis $z_0,z_1$ of $\mathcal K$, at least one of
\begin{equation}\label{eq:finiteselection}
 z_0+u z_1,\qquad u=0,1,\ldots,2N+2,
\end{equation}
avoids them all: a proper line contains at most one of these distinct vectors. Choose such a pair $(q,p)$ and set
\begin{equation}\label{eq:pairedjumps}
 L_1=O(q(B)e_1),\qquad L_2=O(p(B)e_1).
\end{equation}
Their last nonzero Majorana coordinates are exactly $2r$ and $2R$. They therefore have exact prefix ranges $r$ and $R$, and
\begin{equation}\label{eq:exchange}
 \J(L_1)=L_2,\qquad \J(L_2)=L_1.
\end{equation}
Use equal positive covariance weights. Both coefficient vectors are cyclic, since the polynomial multipliers are nonzero on the spectrum.

\subsection{Established coherent completion}\label{sec:completion}
For either the self-reversed jump or the exchanged pair, let $S=\sum_\alpha L_\alpha^\dagger L_\alpha$ and $r_\rho=\rho^{1/2}$. The standard KMS completion~\cite{fagnola2010,ding2025} solves
\begin{equation}\label{eq:sylvester}
 G r_\rho+r_\rho G=\tfrac i2(Sr_\rho-r_\rho S).
\end{equation}
The positive eigenvalue sums of $r_\rho$ give a unique Hermitian solution. In an energy eigenbasis,
\begin{equation}\label{eq:tanh}
 G_{ab}=\frac i2\tanh\!\left(\frac{\beta(E_a-E_b)}4\right)S_{ab}.
\end{equation}
This fixes the irrelevant scalar gauge by zero diagonal in that basis. Degenerate energies cause no singularity.

For a direct convention check, put $K=-S/2-iG$. Equation~\eqref{eq:sylvester} is $K r_\rho=r_\rho K^\dagger$. Thus $K^\dagger X+XK$ is KMS self-adjoint. The completely positive part is KMS self-adjoint by \eqref{eq:jfixed} or \eqref{eq:exchange}. Their sum is a unital strict-KMS generator and has $\rho$ stationary. Both $S$ and $G$ are scalar plus quadratic in Majoranas. A bilinear Majorana operator may span the chain as a spin string, so this does not bound the physical range of $G$.

\paragraph{Construction recipe.}
For a specified chain, form $B$ and solve the real interpolation system \eqref{eq:balancedinterp} (or \eqref{eq:pairinterp}). In the paired case, use \eqref{eq:finiteselection} to select full-degree polynomials with no spectral-node zeros. Form the polynomial endpoint vector(s) and their physical jump(s) through $O(v)$. Then solve \eqref{eq:sylvester} for $G$. If a rate normalization is desired, divide the jumps by the square root of their total centered strength and $G$ by that strength. The next argument proves convergence; solving the interpolation and completion equations alone establishes only the KMS and stationarity conditions.

\subsection{Primitivity from modular cyclicity}\label{sec:primitive}
We give the finite-dimensional fixed-algebra argument to separate stationarity from convergence. The relevant fixed-algebra and conditional-expectation facts are standard~\cite[Lemma~3]{ding2025}\cite[Proposition~1(iv)--(v)]{bardet2022}; it is the fixed algebra that is modular invariant. No modular covariance of $\Lgen$ is assumed.

For a fixed observable $X$, faithfulness and stationarity applied to
\begin{equation}\label{eq:carreduchamp}
\begin{split}
 &\Lgen(X^\dagger X)-\Lgen(X^\dagger)X-X^\dagger\Lgen(X)\\
 &\hspace{2em}=\sum_\alpha[L_\alpha,X]^\dagger[L_\alpha,X]
\end{split}
\end{equation}
give $[L_\alpha,X]=0$. Applying the same argument to $X^\dagger$ gives commutation with all adjoints. The dissipator then vanishes on $X$, so $[G,X]=0$ as well. Conversely these commutation relations imply $\Lgen(X)=0$. Thus the fixed observables form the unital $*$-algebra
\[
 \mathcal M=\ker\Lgen
 =\{G,L_\alpha,L_\alpha^\dagger:\alpha\}'.
\] The ergodic mean of the semigroup is a $\rho$-preserving completely positive conditional expectation onto $\mathcal M$.

To see its modular invariance directly, write
\[
 \mathcal M=\bigoplus_\alpha
 \bigl(\mathcal B(\mathcal H_{a,\alpha})\otimes\Id_{b,\alpha}\bigr).
\]
Bimodularity makes the expectation the identity on each $a$ factor and a state functional on each $b$ factor, while discarding off-diagonal blocks. Preservation of faithful $\rho$ forces a corresponding block decomposition $\rho=\bigoplus_\alpha\rho_{a,\alpha}\otimes\omega_{b,\alpha}$, including weights in the first factors. Hence $\rho^{it}\mathcal M\rho^{-it}=\mathcal M$.

For fixed $X$, modular invariance places $\rho^{-it}X\rho^{it}$ in $\mathcal M$, so it commutes with $L$. Conjugating this relation shows that $X$ commutes with the entire modular orbit of any one jump $L=O(v)$:
\begin{equation}\label{eq:modular}
 [X,\rho^{it}L\rho^{-it}]=0,
 \qquad\rho^{it}L\rho^{-it}=O(e^{2it\beta B}v).
\end{equation}
Cyclicity and the simple spectrum make these coefficient vectors span $\C^{2N}$; their derivatives at zero give the full Krylov basis. Thus $X$ commutes with every Majorana, and therefore with the full spin matrix algebra. It is scalar.

KMS self-adjointness makes $\Lgen$ similar to a Hermitian operator. Unital complete positivity puts its spectrum in the nonpositive real axis, and its zero eigenvalue is simple. All other eigenvalues are strictly negative at each finite size. This proves primitive Gibbs convergence and completes the attainment claims of Theorem~\ref{thm:frontier}.

For $r<R$, the pair has covariance rank two because its terminal supports differ. Rank one cannot attain the unbalanced frontier: if an actual short nonscalar jump spans the entire canonical noise space, all centered noise can be represented at range $r\le\lfloor N/2\rfloor$, contradicting the lower bound. At the odd balanced endpoint the self-reversed polynomial from Section~\ref{sec:onejump} supplies rank one through the admissible pair $(p,p)$ in~\eqref{eq:pairinterp}. In even chains the one-jump optimum $R_*$ and the unequal-range rank-two frontier are compatible: they impose different requirements on the smallest jump.

\section{Consequences for general noise and rates}\label{sec:consequences}
\subsection{Exhaustive noise reduction on odd chains}
\begin{corollary}[Noise at the sharp range]\label{cor:degree}
Let $N$ be odd and $R=(N+1)/2$. Every nonscalar centered jump in an interval-$R$ strict-KMS representation has hull exactly $R$. Its even part is at most quadratic in Majoranas. Its odd part vanishes on interior intervals and, at an endpoint, is linear in that endpoint's Jordan--Wigner coordinates in a two-dimensional complex screened space.
\end{corollary}
\begin{proof}
For an actual interval of length $r<R$, Lemma~\ref{lem:screen} has $r+R\le N$. For $r=R$, its degree ceiling is $2(r+R-N)=2$, and its boundary odd-screen dimension is $\binom2k$, nonzero only at odd degree one. Apply the $\T$-screen lemma to $A_\alpha^\dagger$ through \eqref{eq:individualscreen}; taking the adjoint preserves physical support and Clifford degree.
\end{proof}
Right-boundary odd operators have degree $2N-1$ in the left convention, or degree one in the right convention. The statement retains quadratic jumps and complex even/odd covariance coherences. It therefore does not imply Gaussian dynamics or permit an unqualified use of third quantization, whose linear-noise setting is different~\cite{prosen2008}. For even $N$ at its optimal range the even ceiling is four; the quadratic-only conclusion has deliberately been restricted to odd chains.

\subsection{A reduced feasibility formulation}\label{sec:cone}
Fix the odd chain at $R=(N+1)/2$ and a desired coherent range $R_c$. The variables below describe centered local noise; feasibility returns a strict-KMS generator, while primitivity is a separate requirement. For each length-$R$ interval, compute its quadratic screened space from the forbidden-hull rows of $\bigwedge^2F$, and append the two odd screened directions at either physical boundary. Use the adjoint conjugation when screening $\J$ rather than $\T$. Let $V_I$ embed the resulting complex basis into global Clifford coordinates. A local positive covariance has the form
\begin{equation}\label{eq:blockcone}
 Q=\sum_I V_I C_I V_I^\dagger,\qquad C_I\succeq0.
\end{equation}
If reversal is represented as $z\mapsto K\overline z$, the full KMS covariance condition is the real-linear equation
\begin{equation}\label{eq:reducedkms}
 Q=K\overline Q K^\dagger.
\end{equation}
Compute $S$ from the local blocks, obtain $G$ by \eqref{eq:sylvester}, and set its forbidden physical-hull coefficients to zero. All these latter constraints are linear in the real and imaginary entries of the $C_I$.

Necessity follows from Corollary~\ref{cor:degree}. Conversely, positive factorization of every $C_I$ reconstructs actual interval-local jumps; \eqref{eq:reducedkms} and coherent completion give strict KMS symmetry. Thus this is an exhaustive feasibility description for the \emph{centered canonical} coherent operator. It also describes an uncentered representation's coherent-range constraint whenever $R_c\ge R$, including a common-range constraint. If $R_c<R$, centering can change that separate bound by \eqref{eq:center}; the formulation does not silently optimize over those extra local gauge shifts.

There are $O(N)$ positive blocks of size $O(N^2)$, hence $O(N^5)$ real covariance variables. Products required for $S$ have degrees $0,1,2,3,4,2N-3,2N-1$. Local blocks do not multiply independent left and right odd sectors together. Complementary high degrees can be handled by Hodge complementation and $F^{-\mathsf T}$, so completion uses $O(N^4)$ Clifford coordinates. This is a dimension statement. It gives neither polynomial bit complexity nor good conditioning, and includes the zero generator; primitivity requires a separate argument.

\subsection{Gap ceiling at fixed total strength}
Normalize noise using the invariant centered quantity
\begin{equation}\label{eq:nu}
 \nu=\sum_\alpha\tau(A_\alpha^\dagger A_\alpha)
 =\nu_2+\nu_o,
\end{equation}
where the two terms are the quadratic-even and odd contributions. Define
\begin{equation}\label{eq:susceptibility}
 E=\max_j\epsilon_j,\qquad
 \chi_\beta=\Var_\rho(H)
 =\sum_{j=1}^N\epsilon_j^2\sech^2(\beta\epsilon_j).
\end{equation}
\begin{proposition}[Energy-variance ceiling]\label{prop:gap}
Every primitive strict-KMS generator in Corollary~\ref{cor:degree} satisfies
\begin{equation}\label{eq:gapceiling}
 \gap(\Lgen)\le
 \frac{E^2(32\nu_2+4\nu_o)}{\chi_\beta}
 \le\frac{32E^2\nu}{\chi_\beta}.
\end{equation}
If $0<a_{\min}\le|a_\ell|\le a_{\max}$ uniformly, then
\begin{equation}\label{eq:explicitgap}
 \gap(\Lgen)\le
 \frac{128a_{\max}^2\cosh^2(2|\beta|a_{\max})}
 {(2N-1)a_{\min}^2}\,\nu.
\end{equation}
\end{proposition}
\begin{proof}
Commutation with $H$ has coefficient norm at most $2E$ on linear Majoranas and at most $4E$ on quadratic ones. Majorana monomials are orthonormal for $\tau$. For the even Gaussian target, its two-point matrix $C_{ij}=\Tr(\rho\gamma_i\gamma_j)$ obeys $0\preceq C\preceq2I$. Wick's rule bounds a centered quadratic operator $Y_2$ with coefficient vector $q$ by
\[
 \norm{Y_2-\Tr(\rho Y_2)\Id}_{2,\rho}^2
 =q^\dagger(\bigwedge^2C)q\le4\norm q_2^2,
\]
where $\norm X_{2,\rho}^2=\Tr(\rho X^\dagger X)$. A linear form has squared $\rho$-norm at most twice its squared coefficient norm. The same bound applies after multiplying by parity $P=\prod_jZ_j$, which commutes with both $H$ and $\rho$. Since $\Tr(\rho[H,Y_2])=0$, these estimates give
\begin{align*}
 \norm{[H,A^{(2)}]}_{2,\rho}^2&\le64E^2\norm{A^{(2)}}_{2,\tau}^2,\\
 \norm{[H,A^{(o)}]}_{2,\rho}^2&\le8E^2\norm{A^{(o)}}_{2,\tau}^2.
\end{align*}
Even/odd cross terms vanish against the parity-even target. Each proper-interval jump contains odd noise from at most one physical boundary.

Let $\widetilde H=H-\Tr(\rho H)\Id$. It commutes with $\rho$, so its KMS norm squared is $\chi_\beta$. Stationarity and \eqref{eq:carreduchamp} yield
\[
 -\ip{\widetilde H}{\Lgen(\widetilde H)}_\rho
 =\tfrac12\sum_\alpha\Tr\bigl(\rho[A_\alpha,H]^\dagger[A_\alpha,H]\bigr).
\]
The Rayleigh quotient for the KMS-self-adjoint generator proves \eqref{eq:gapceiling}. Finally $E\le2a_{\max}$ and $\sum_j\epsilon_j^2=\sum_\ell a_\ell^2$, whence
\[
 \chi_\beta\ge(2N-1)a_{\min}^2\sech^2(2|\beta|a_{\max}).
\]
This proves \eqref{eq:explicitgap}.
\end{proof}
Under the displayed uniform upper and lower coupling bounds, the ceiling is $O(\nu/N)$ at fixed finite temperature and fixed total centered noise strength. A fixed \emph{per-site} budget allows $\nu$ to grow with $N$. Thus an order-one gap for an extensive sum of bounded quasi-local site contributions, as in Ref.~\cite{bergamaschi2025}, is compatible both with this normalization and with the different locality convention. No matching gap lower bound is established, and the interpolation constructions can have very small gaps. A gap ceiling alone is not a trace-distance preparation-time estimate.

\subsection{Further consequences}
At fixed $N,R,\beta\ne0$ with $N\ge2R$, the lower obstruction holds on an open dense, full-measure set of general nearest-neighbor Hamiltonians. The same support leakage bounds the defect of KMS reversibility for any interval-$R$ GKSL representation. Appendix~\ref{app:defect} gives the analytic rank-witness argument and the normalized Choi bound. These are finite-parameter lower obstructions; they give neither a matching interacting construction nor a uniform quantitative tail barrier.

\section{Constraining coherent locality}\label{sec:joint}
The unrestricted coherent completion in Theorem~\ref{thm:frontier} is a material resource. A finite example makes its role explicit. Fix the energy scale and
\begin{equation}\label{eq:hzero}
 H_0=\sqrt5(Z_1+Z_3)+3Z_2
       +\sqrt8(X_1X_2+X_2X_3).
\end{equation}
The inverse temperature is measured in the energy units of \eqref{eq:hzero}; multiplying $H_0$ by a positive constant rescales the boundary inverse temperature reciprocally. Its one-particle links are $\sqrt{\ell(6-\ell)}$, $\ell=1,\ldots,5$, in the familiar binomial/perfect-transfer family~\cite{christandl2004}. That model and its spin-rotation representation are established; here they provide exact finite certificates.

Let $\vartheta>1$ be the real root of $\vartheta^3-\vartheta^2-\vartheta-1=0$, and set
\begin{equation}\label{eq:betac}
 \beta_c=\log\vartheta\simeq0.609377863436006.
\end{equation}
\begin{proposition}[Three-spin common range]\label{prop:phase}
For the Gibbs target of \eqref{eq:hzero}, the minimum common range of a primitive strict-KMS generator is
\begin{equation}\label{eq:phase}
 R_{\rm common}(\beta)=
 \begin{cases}
 1,&\beta=0,\\
 2,&0<|\beta|\le\beta_c,\\
 3,&|\beta|>\beta_c.
 \end{cases}
\end{equation}
The range-two construction uses four jumps in the open feasible interval and two at its nonzero-temperature endpoints. Beyond the boundary there is no nonzero common-range-two dissipative generator, even with arbitrary complex nonlinear local jumps.
\end{proposition}

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{figures/common_range.pdf}
\caption{Minimum common jump/coherent range for the fixed three-spin Hamiltonian in Eq.~\eqref{eq:hzero}, as given by Proposition~\ref{prop:phase}. The endpoint $|\beta|=\beta_c$ belongs to the range-two branch. The separate point at $\beta=0$ is the local-depolarization limit. This is a finite exact feasibility boundary, not a thermodynamic phase transition.}\label{fig:common}
\end{figure}

This is a finite-system boundary in exact generator feasibility. It is not a thermodynamic transition or a claim about a family of mixing times. The jump-only optimum remains two at every finite $\beta\ne0$.

Appendix~\ref{app:three} supplies the explicit jumps and the complete finite reduction. Its proof first screens every local jump, then averages the positive covariance without losing nonzero strength. A strict positivity exclusion removes the even sector; the remaining nonnegative odd rates obey one cancellation equation. An explicit cyclic jump proves primitive attainment. In brief, put $t=e^\beta$ and
\begin{equation}\label{eq:nd}
\begin{split}
 n(t)&=(t^3-t^2-t-1)(t^3+t^2+t-1),\\
 d(t)&=(t^3-t^2+t+1)(t^3+t^2-t+1)>0.
\end{split}
\end{equation}
Legitimate symmetry averaging of any putative generator, followed by a positivity exclusion of the complete even sector, reduces necessity to
\begin{equation}\label{eq:ratecone}
 n(t)p+d(t)q=0,\qquad p,q\ge0.
\end{equation}
It has a nonzero solution exactly when $\vartheta^{-1}\le t\le\vartheta$, treating $t=1$ separately. The positive construction uses $q/p=-n/d$. At $t=3/2$ this ratio is $539/1189$; at $t=2$ it is $-13/77$, and a positive cancellation is impossible. The exclusion is derived from the complete noise cone, not merely from failure of the displayed ansatz.

\paragraph{Example: jump and coherent support.}
For the same $H_0$, take $\beta=2\log2>\beta_c$. The one-jump interpolation construction gives the unnormalized operator
\begin{equation}\label{eq:concretejump}
\begin{split}
 L={}&\tfrac{1156}{9}X_1-\tfrac{4556i\sqrt5}{75}Y_1\\
 &-\tfrac{118\sqrt{10}}5 Z_1X_2
   +6i\sqrt{10}\,Z_1Y_2 .
\end{split}
\end{equation}
It has exact range two and, with its completion \eqref{eq:sylvester}, is a primitive strict-KMS sampler. Proposition~\ref{prop:phase} implies that this completion must contain range-three terms. Thus a local jump is achievable at this temperature, while a common-range-two generator is not. The witness is an explicit instance of the established general construction, not a new ansatz for the joint problem.

At $\beta=\beta_c$, the complete common-range-two generator cone is a single positive ray of noise rank two. After normalization to $\nu=1$, its full operator-space gap lies between $0.03533809$ and $0.03533810$. Appendix~\ref{app:boundaryray} states the result with its explicit witness, decisive positivity identities, and exact spectral certificate. This finite statement supplies neither a general-size joint-support law nor a scalable gap bound.

\section{Evidence and reproducibility}\label{sec:verification}
The general support theorem, interpolation, primitivity, degree reduction, and gap ceiling have analytic proofs. The three-spin classification also uses exact finite certificates. Selected original checkers were replayed during this revision: the one-jump, exchanged-pair, all-temperature family, and full boundary-spectrum checks passed. Finite arithmetic and floating-point diagnostics are distinguished from the all-size arguments.

The supplied accepted Lean evidence covers a narrower actual nonzero stationary boundary witness, specified finite interfaces, and a literal interpolation/selection supplement. It does not establish the full support frontier, primitivity, or the full boundary ray and gap. Appendix~\ref{app:verification} records the exact division of evidence. No new Lean build was performed in this revision.

\section{Discussion}\label{sec:discussion}
The support inequality $r+R\ge N+1$ identifies an exact obstruction for individual spin operations under thermal reversal. Positivity of the noise covariance makes it apply to each jump even when detailed balance is only global. Its attainment shows that the obstruction is sharp when coherent control is unrestricted. The odd-chain degree reduction then characterizes the remaining freedom without assuming linear noise in advance.

Several assumptions delimit this conclusion. The chain is open; a periodic chain needs a separate treatment of Jordan--Wigner sectors and the missing endpoints. Nonzero fields and bonds make the one-particle path irreducible and its spectrum nonzero. At $\beta=0$, local depolarization is available, and commuting or disconnected targets have other local constructions. General Gibbs-preserving dynamics without KMS symmetry are not classified here. Neither are microscopic bath implementations or time-dependent local preparation protocols.

The distinction between strict support and decaying tails also remains quantitative. A jump may evade the theorem through an arbitrarily small remote component; no lower bound on that component's weight is proved. Quasi-local Gibbs samplers~\cite{chen2025,chen_nature2025,ding2025} and all-temperature constant-gap results for an extensive sum of quasi-local terms~\cite{bergamaschi2025} are compatible with the present conclusions. Recent Petz block-update rapid-mixing and Gaussian-sampler entropy-contraction results also use quasi-local recovery or filtered operations~\cite{kim2026,chen_ding_lu2026}; the size of an erased block alone is not the support of its full recovery map. Both the locality convention and rate normalization must be retained when comparing them with \eqref{eq:gapceiling}.

The main unresolved problem is a general-size joint law for jump and coherent support. Section~\ref{sec:cone} supplies a complete reduced cone on odd chains but does not solve it. A second unresolved question is whether a support-matched construction can approach the fixed-total-strength ceiling with controlled conditioning. The exact three-spin boundary answers neither large-size question. Other retained branches, including CAR-local results, a certified failure of an overbroad Jacobi covariance conjecture, five-spin cancellation, and a local five-coupling boundary with directional curvature, are indexed in the accompanying deferred-findings note rather than combined into a second narrative here.

\balance
\section*{Author contribution and AI involvement}
Mark Gladden directed and orchestrated the research and manuscript preparation through EQP AI, independent research laboratory, setting the research objectives and controlling the iterative development, criticism, revision, and scoped verification workflow. OpenAI models contributed substantively to hypothesis generation, mathematical derivations and proof drafts, computational code, literature comparison, internal criticism, formalization, and writing. This disclosure does not assign every derivation to the human author or claim unrecorded manual verification or compute totals. Internal AI reviews, including reviews blinded to earlier assessments, are research controls rather than external human peer review. The analytic results outside the stated formal scope remain subject to independent mathematical review.

\section*{Code and supporting material}
The editable supplement contains the LaTeX and bibliography, figure-generation code, selected retained derivations, finite certificates and checkers, exact formal-scope records, and source/version URLs. Appendix~\ref{app:verification} gives the checker-to-claim map. The build and replay helpers use relative paths and already installed dependencies. The original cumulative archive remains the source of record; no new full-text comparison PDFs are required to build or check this paper. A public archive identifier has not been assigned in this preparation.

\section*{Acknowledgments}
The author acknowledges the researchers cited where their methods enter, particularly the work on KMS generator structure, quasi-local stabilization, total positivity, exponential interpolation, and quantum Gibbs sampling, and the contributors to Lean and mathlib. Citation implies neither participation in this project nor endorsement of its conclusions.

\clearpage
\nobalance
\onecolumn
\appendix
\section{Generic targets and the finite-size reversibility defect}\label{app:defect}
\subsection{The interacting rank witness and leakage constant}
The lower obstruction extends beyond the quadratic family in one direction. Fix $N,R,\beta\ne0$, with $N\ge2R$, and let the Hamiltonian range over all real one-site and nearest-neighbor two-site Pauli coefficients. For each interval, the matrix of
\begin{equation}\label{eq:leakagemap}
 P_R^\perp\T\big|_{\A_I\ominus\C\Id}
\end{equation}
is real analytic in those coefficients; $P_R^\perp$ is Hilbert--Schmidt projection onto $\Srange_R^\perp$. Its Gram determinant is nonzero at an Ising witness by Lemma~\ref{lem:screen}. The zero set of a nonzero real-analytic function has empty interior and Lebesgue measure zero. There are finitely many intervals. Thus an open dense, full-measure set of interacting nearest-neighbor targets has the same equal-range obstruction. This argument supplies no matching interacting construction or uniform neighborhood size.

In a common translation-invariant coefficient family, at a fixed $\beta\ne0$, taking a countable intersection over finite sizes yields a residual full-measure set with the obstruction at every finite size. The temperature is fixed before this intersection. It does not justify an all-temperatures assertion for one generic coefficient choice.

The same leakage gives a quantitative but potentially very small finite-size bound. For any target with \eqref{eq:scalarscreen} at equal range, define
\begin{equation}\label{eq:kappa}
 \kappa=\min_{|I|=R}\sigma_{\min}
 \left(P_R^\perp\T\big|_{\A_I\ominus\C\Id}\right)>0.
\end{equation}
The norms here use $\tau$, not Gibbs weighting. For any GKSL generator admitting an interval-$R$ jump representation, without assuming KMS symmetry, let $\Lgen^\sharp$ be its KMS adjoint and set
\begin{equation}\label{eq:revdefect}
 \varepsilon_{\rm rev}=\inf_{K=K^\dagger}
 \norm{(\Lgen-\Lgen^\sharp-i[K,\cdot])_*}_\diamond,
\end{equation}
then
\begin{equation}\label{eq:defect}
 \varepsilon_{\rm rev}\ge\kappa^2\nu.
\end{equation}
The Choi compression proof and its relaxation-gap and local-Kraus consequences follow below. These constants are finite-size quantities. The supplied six-spin uniform-Ising diagnostic with $|g_j|=0.8$ and $|J_j|=1.0$ at $R=3$, $\beta=0.8$ finds a boundary leakage singular value near $1.813\times10^{-12}$; it illustrates why positivity is not an order-one practical barrier, and is not a certified lower bound on the global $\kappa$.

\subsection{The Choi leakage bound}
This appendix gives the retained operational consequence of the equal-range support lemma. It applies to any faithful target for which the local leakage constant \eqref{eq:kappa} is positive, including the Ising and fixed-parameter generic targets above, and to GKSL generators admitting an interval-$R$ jump representation. KMS symmetry is not assumed when measuring the defect.

Let $\Gamma_\rho(X)=\rho^{1/2}X\rho^{1/2}$. The KMS adjoint is
\[
 \Lgen^\sharp=\Gamma_\rho^{-1}\Lgen_*\Gamma_\rho.
\]
Keep the normalized convention $\ket{X}=(X\otimes\Id)\ket\Omega$, so $\langle X|X\rangle=\tau(X^\dagger X)$, and let $C(\Phi)=(\Phi\otimes\operatorname{id})(\ket\Omega\bra\Omega)$, where $\ket\Omega=d^{-1/2}\sum_j\ket j\otimes\ket j$. Identify $P_R^\perp$ with the corresponding projection in vectorized space. Since $\Id\in\Srange_R$, double compression removes every left- or right-multiplication term. For any Hermitian $K$, it also removes the local forward completely positive part, leaving
\begin{equation}\label{eq:choileakage}
\begin{split}
 &P_R^\perp C\bigl((\Lgen-\Lgen^\sharp-i[K,\cdot])_*\bigr)P_R^\perp\\
 &\qquad=-\sum_\alpha
 \ket{P_R^\perp\J(L_\alpha)}\bra{P_R^\perp\J(L_\alpha)}.
\end{split}
\end{equation}
This is negative semidefinite, so its trace norm is the sum of the displayed squared norms. The normalized Choi trace norm is at most the diamond norm, and compression cannot increase trace norm. Centering removes no leakage because $\J(\Id)=\Id$. Dagger is an antiunitary map on the $\tau$-orthogonal traceless input space; thus the singular-value bound for $P_R^\perp\T$ also bounds $P_R^\perp\J$. Consequently
\[
 \norm{(\Lgen-\Lgen^\sharp-i[K,\cdot])_*}_\diamond
 \ge\sum_\alpha\norm{P_R^\perp\J(A_\alpha)}_{2,\tau}^2
 \ge\kappa^2\nu.
\]
Taking the infimum over $K$ proves \eqref{eq:defect}. This calculation also makes the arbitrary-jump obstruction transparent: exact balance cannot cancel a nonzero reversed leakage contribution against another positive noise term or a coherent correction.

For a primitive GKSL generator, define the spectral relaxation gap by $g=\min_{\lambda\ne0}[-\operatorname{Re}\lambda(\Lgen)]$. The superoperator trace identity is
\[
 \Tr_{\rm super}\Lgen
 =\sum_\alpha\bigl(|\Tr L_\alpha|^2
                 -d\Tr(L_\alpha^\dagger L_\alpha)\bigr)
 =-d^2\nu.
\]
There are $d^2-1$ nonzero eigenvalues, counted with algebraic multiplicity. Summing their negative real parts gives $\nu\ge(1-d^{-2})g$, hence
\begin{equation}\label{eq:defectgap}
 \varepsilon_{\rm rev}\ge\kappa^2(1-d^{-2})g.
\end{equation}
This is a spectral statement, without a general finite-time mixing estimate. When $\rho$ is not stationary, the algebraic reverse remains defined but need not have a Markov interpretation.

There is also a channel consequence. If a unital Heisenberg channel $\Phi(X)=\sum_a K_a^\dagger X K_a$ has an interval-$R$ Kraus representation and $\Phi^\sharp=\Gamma_\rho^{-1}\Phi_*\Gamma_\rho$, the same compression yields
\begin{equation}\label{eq:channel}
 \norm{(\Phi-\Phi^\sharp)_*}_\diamond
 \ge\kappa^2\bigl[1-F_e(\Phi_*,\Id/d)\bigr],
\end{equation}
where $F_e(\Phi_*,\Id/d)=d^{-2}\sum_a|\Tr K_a|^2$. Here $\sum_a\norm{K_a-\tau(K_a)\Id}_{2,\tau}^2=1-F_e$. Exact KMS symmetry therefore forces the channel to be the identity. A composition of local channels usually has global Kraus products and is outside this single-representation hypothesis.

\section{Exact three-spin construction and certificates}\label{app:three}
This appendix records enough of the finite reduction to reproduce Proposition~\ref{prop:phase}, together with the retained certificate route for Proposition~\ref{prop:ray}. All identities use the fixed energy convention \eqref{eq:hzero}. The zero-indexed real gauge used below is
\begin{equation}\label{eq:zeta}
 \zeta_k=(-i)^k\sqrt{\binom5k}\,\gamma_{k+1},
 \qquad k=0,\ldots,5 .
\end{equation}
For $O_\zeta(v)=\sum_jv_j\zeta_j$, coefficients are columns: $\T(O_\zeta(v))=O_\zeta(Fv)$.

\subsection{Thermal transport and complete local screens}
Put $t=e^\beta$, $c=(t+t^{-1})/2$, and $s=(t-t^{-1})/2$. In these coefficient coordinates the one-particle generator has $h_{j,j+1}=5-j$ and $h_{j,j-1}=j$, with zero diagonal. Its thermal matrix is
\begin{equation}\label{eq:binomialheat}
 F_{ij}=[x^j](c+sx)^{5-i}(s+cx)^i,
 \qquad i,j=0,\ldots,5.
\end{equation}
The generator $h$ has spectrum $-5,-3,-1,1,3,5$, and $F=e^{\beta h}$. Grade-$k$ thermal coefficients are the $k\times k$ minors of $F$. With
\[
 \delta_I=(-1)^{|I|(|I|-1)/2+\sum_{i\in I}i},
 \qquad \zeta_I^\dagger=\delta_I\zeta_I,
\]
the reversal-screen entries are $\delta_J\det F[I,J]$. Input columns are the monomials on the selected two-spin interval, and forbidden rows are the Pauli strings of physical hull three.

For all $t>0$, $t\ne1$, the complete left local screen has degree-$1,2,3,4$ nullities $(2,2,0,0)$. Explicit nonzero maximal minors for these degrees are, respectively,
\begin{equation}\label{eq:screenminors}
\begin{gathered}
 -\frac{(t-1)^8(t+1)^8}{256t^8},\\
 \frac{5(t-1)^{11}(t+1)^{11}(t^2+1)^{11}}{262144t^{22}},\\
 \frac{5(t-1)^9(t+1)^9(t^2+1)^{15}}{262144t^{24}},\\
 \frac{(t-1)(t+1)(t^2+1)^7}{64t^8}.
\end{gathered}
\end{equation}
The exact certificate includes the selected rows and columns and matching independent nullvectors, so these are rank statements throughout the domain, not generic symbolic ranks without exceptional-parameter control. Physical reflection gives right survivors at degrees five and two in the left convention.

\subsection{Symmetry reduction and even-noise exclusion}
For the specified real, parity- and reflection-invariant target, average any feasible generator over parity, complex conjugation, and physical reflection. Complex conjugation acts as $L\mapsto\overline L$ and $G\mapsto-\overline G$. These operations preserve common range two, complete positivity, and strict KMS symmetry. A nonzero positive centered covariance remains nonzero under the average because its trace is unchanged. This necessity argument does not require the average to preserve primitivity.

The averaged covariance is real and parity block diagonal. The averaged $G$ is parity even, purely imaginary Hermitian, and reflection invariant. On each boundary the two odd reversal eigenvectors have signs $+$ and $-$; the odd covariance is diagonal in that real basis. Reflection equates its two left rates to the corresponding right rates, denoted $p,q\ge0$.

For completeness, take $u=t^4$. A left even-screen basis has its six coefficient rows ordered as $01,02,03,12,13,23$:
\begin{equation}\label{eq:evenbasis}
 U_2=\begin{pmatrix}
 \frac{20(u+1)(u^2+6u+1)}{(u-1)^3}&-\frac{20(u+3)(3u+1)}{(u-1)^2}\\
 \frac{5(u+3)(3u+1)}{(u-1)^2}&-\frac{40(u+1)}{u-1}\\
 \frac{5(u+1)}{u-1}&-10\\
 \frac{3(u+1)}{u-1}&-6\\
 1&0\\0&1
 \end{pmatrix}.
\end{equation}
Let its positive covariance be $C_e=\left(\begin{smallmatrix}x&y\\y&z\end{smallmatrix}\right)$; the right block is its physical reflection. One coefficient of the global KMS covariance equation gives
\begin{equation}\label{eq:evenfirst}
 x-\frac{8(u+1)}{u-1}y+16z=0.
\end{equation}
The grade-four contribution to $S$ is $\sigma\Omega$, where $\Omega=\zeta_{0123}+\zeta_{2345}$ and
\begin{equation}\label{eq:evensigma}
\begin{split}
 \sigma={}&\frac{20(3u^2+8u+3)}{(u-1)^2}x\\
 &-\frac{160(u+1)(u^2-4u+1)}{(u-1)^3}y
 -\frac{640u}{(u-1)^2}z.
\end{split}
\end{equation}
The allowed local grade-four monomials are real Hermitian, while the averaged $G$ is purely imaginary Hermitian. Its grade-four part must vanish. Coherent completion therefore forces $(I-\T)\sigma\Omega=0$. The explicitly nonzero coefficient
\[
 [(I-\T)\Omega]_{0123}
 =-\frac{(t^4-1)^2(t^8+30t^4+1)}{128t^8}
\]
gives $\sigma=0$. Solving with \eqref{eq:evenfirst} yields
\begin{align*}
 y&=\frac{(u+3)(3u+1)}{8(u-1)(u+1)}x,\\
 z&=\frac{u^2+6u+1}{8(u-1)^2}x,
\end{align*}
and hence
\begin{equation}\label{eq:evendet}
 \det C_e=-\frac{(u-1)^2}{64(u+1)^2}x^2.
\end{equation}
Positivity forces the entire even block to zero. All equalities here are coefficients of the global covariance and coherent equations, so inter-neighborhood cancellation has been included.

\subsection{Positive rates and the explicit sampler}
The odd reversal eigenvectors can be chosen as
\begin{equation}\label{eq:aplus}
\begin{split}
 A_+(t)={}&10(t+1)(t^2+1)^2\zeta_0\\
 &+2(t-1)(t^2+1)(3t^2+4t+3)\zeta_1\\
 &+(t-1)^2(t+1)(3t^2+2t+3)\zeta_2\\
 &+(t-1)^3(t+1)^2\zeta_3,
\end{split}
\end{equation}
\begin{equation}\label{eq:aminus}
\begin{split}
 A_-(t)={}&10(t-1)(t^2+1)^2\zeta_0\\
 &+2(t+1)(t^2+1)(3t^2-4t+3)\zeta_1\\
 &+(t-1)(t+1)^2(3t^2-2t+3)\zeta_2\\
 &+(t-1)^2(t+1)^3\zeta_3.
\end{split}
\end{equation}
They obey $\J(A_\pm)=\pm A_\pm$. The minus sign does not change positivity of a jump's dissipator: its completely positive part is still KMS symmetric.

Let $G_+$ and $G_-$ be the completions of the reflected plus and minus pairs. Their only potentially nonzero physical-width-three quadratic coefficients are equal at $04$ and $15$, and are respectively $-K(t)n(t)$ and $-K(t)d(t)$, where
\[
 K(t)=\frac{10(t-1)^4(t+1)^4(t^2+1)^4}{(t^4+1)(t^8+1)}>0.
\]
This proves \eqref{eq:ratecone}. The factors of $d$ are positive for $t>0$. The two factors of $n$ have respective positive roots $\vartheta$ and $1/\vartheta$, and their signs give $n(t)\le0$ exactly between those roots. Every nonzero feasible solution has $p>0$ and $\eta(t):=q/p=-n(t)/d(t)\ge0$.

Use the four jumps
\begin{equation}\label{eq:fourjumps}
 A_+,\quad\sqrt\eta A_-,\quad
 \mathcal R(A_+),\quad\sqrt\eta\,\mathcal R(A_-).
\end{equation}
Their common completion is manifestly range two:
\begin{equation}\label{eq:gfamily}
 G=i\bigl[a_G(\zeta_0\zeta_2+\zeta_3\zeta_5)
           +b_G(\zeta_1\zeta_3+\zeta_2\zeta_4)\bigr],
\end{equation}
with
\begin{equation}\label{eq:gcoefficients}
\begin{split}
 a_G&=-\frac{80t(t-1)^2(t+1)^2(t^2+1)^3P_8(t)}
 {(t^4+1)d(t)},\\
 b_G&=\frac{16t(t-1)^2(t+1)^2(t^2+1)P_{12}(t)}
 {(t^4+1)d(t)},\\
 P_8(t)&=t^8+2t^6+4t^4+2t^2+1,\\
 P_{12}(t)&=t^{12}+9t^8+4t^6+9t^4+1.
\end{split}
\end{equation}
These formulas use the unnormalized jumps in \eqref{eq:fourjumps}. Divide jumps by $\sqrt\nu$ and $G$ by $\nu$ for the normalization \eqref{eq:nu}.

If $v_+$ is the coefficient vector of $A_+$, the exact cyclicity identity is
\begin{equation}\label{eq:cyclicplus}
\begin{split}
 \det[v_+,hv_+,\ldots,h^5v_+]
 ={}&3623878656000\,t^9(2t^2+t+2)^2\\
 &\times(t^4+2t^3+4t^2+2t+1)^2>0.
\end{split}
\end{equation}
The fixed-algebra proof of Section~\ref{sec:primitive} establishes primitivity for every permitted $\beta\ne0$, including $\eta=0$ at both endpoints. Outside the feasible interval, the same cyclic plus jump with unrestricted completion gives common range three. Range one is excluded by Theorem~\ref{thm:frontier}. At $\beta=0$, ordinary single-site depolarization gives range one, without using the singular screen formulas. This proves Proposition~\ref{prop:phase}.

The supplied rational-function certificate and its separate symbolic checker reconstruct the heat matrix by spectral projectors, the physical support/reflection dictionary, all screen minors, the even determinant, full coherent equations, and cyclicity. Their use is finite exact arithmetic over the stated parameter domain; the computed formulas have no unexamined positive-$t$ poles away from $t=1$.

\subsection{The boundary ray and spectral certificate}\label{app:boundaryray}
With $\mathcal R$ denoting physical reflection of the three spins, take
\begin{equation}\label{eq:boundaryjumps}
\begin{split}
 A_L={}&(20\vartheta^2+20\vartheta+10)\zeta_0\\
       &+(6\vartheta^2+4\vartheta+4)\zeta_1\\
       &+(\vartheta^2+2\vartheta)\zeta_2+\zeta_3,\qquad
 A_R=\mathcal R(A_L).
\end{split}
\end{equation}
Their unnormalized completion is
\begin{equation}\label{eq:boundaryg}
\begin{split}
 G_*={}&i\bigl[a_0(\zeta_0\zeta_2+\zeta_3\zeta_5)
             +b_0(\zeta_1\zeta_3+\zeta_2\zeta_4)\bigr],\\
 a_0={}&-240\vartheta^2-200\vartheta-130,\\
 b_0={}&28\vartheta^2+24\vartheta+14.
\end{split}
\end{equation}
Every displayed coherent term has physical range two. The centered total noise strength is
\begin{equation}\label{eq:nustar}
 \nu_*=6840\vartheta^2+5640\vartheta+3720.
\end{equation}
Divide the jumps by $\sqrt{\nu_*}$ and $G_*$ by $\nu_*$ to obtain $\nu=1$.

\begin{proposition}[Boundary rigidity and full gap]\label{prop:ray}
At $(H_0,\beta_c)$, the cone of nonzero strict-KMS common-range-two generators is a single positive ray through \eqref{eq:boundaryjumps}--\eqref{eq:boundaryg}. Its canonical noise rank is two. The normalized generator has a simple zero eigenvalue and full operator-space gap
\begin{equation}\label{eq:finitegap}
 0.03533809<\gap(\Lgen)<0.03533810\qquad(\nu=1).
\end{equation}
\end{proposition}

At $t=\vartheta$, rescaling $A_+$ so that its $\zeta_3$ coefficient is one gives \eqref{eq:boundaryjumps}; the completion and noise norm reduce modulo $\vartheta^3=\vartheta^2+\vartheta+1$ to \eqref{eq:boundaryg} and \eqref{eq:nustar}. These exact formulas also match the supplied formal witness.

The full local screens have rank $11$ on the $15$ nonidentity inputs on each two-spin interval, leaving two even and two odd directions. Parity and conjugation averaging preserve positivity and centered strength. Reflection is not imposed when proving rigidity: the two side covariances are independent.

The strict dual can be made explicit. In the even-screen basis of
\eqref{eq:evenbasis}, its residual identity is
\[
 \Tr(WC_L)+\Tr(WC_R)=0,\qquad
 W=\begin{pmatrix}
 (\vartheta+1)^2/32&(-2\vartheta^2+\vartheta+1)/8\\
 (-2\vartheta^2+\vartheta+1)/8&1
 \end{pmatrix}.
\]
Here $\det W=(\vartheta-1)^2/64>0$ and $W_{11}>0$, so both
positive even blocks vanish. The certificate records the ten-row
functional producing this identity. Parity and conjugation averaging
leave the original covariance diagonal unchanged. The positive-matrix
inequality $|C_{ij}|^2\le C_{ii}C_{jj}$ therefore removes the original
complex even block and all its cross terms as well.

For the odd blocks, use the left plus mode $A_L$ of \eqref{eq:boundaryjumps} and the normalized minus mode
\[
 B_L=10\zeta_0+(6\vartheta^2-4\vartheta-4)\zeta_1
       +(-\vartheta^2+4\vartheta)\zeta_2+\zeta_3,
 \qquad \J(B_L)=-B_L.
\]
Their right modes are physical reflections. These modes have terminal coefficient one; this fixes the normalization in the following identities. In the forbidden quadratic coordinates $i\zeta_0\zeta_4,i\zeta_1\zeta_5$, their coherent coefficient vectors for left/right plus and minus modes are
\[
 a=(A,-A),\quad b=-a,\quad
 A=\frac{40+120\vartheta+150\vartheta^2}{13}>0,
\]
\[
 c=\left(\frac{540+360\vartheta-430\vartheta^2}{17},
 \frac{-140-1000\vartheta+590\vartheta^2}{17}\right),
 \qquad d=(c_2,c_1).
\]
The locality equation is
$p_La+p_Rb+q_Lc+q_Rd=0$, with all rates nonnegative. Since
\[
 \det(a,c)=\det(a,d)
 =-\frac{36800+6400\vartheta+39200\vartheta^2}{221}<0,
\]
taking its determinant with $a$ forces $q_L=q_R=0$, and then
$p_L=p_R$. An original complex side covariance may have a purely
imaginary plus/minus entry, but positivity removes it when its minus
diagonal vanishes. There are no left/right odd cross terms in an
interval-local representation. Unique coherent completion therefore
recovers the claimed positive ray of the original generator.

For the full spectrum, the scalar-free quotient decomposes into blocks of sizes $15,15,19,6,6,1,1$, summing to $63$. Exact inverse matrices establish that none contributes an extra zero mode. The saved characteristic polynomials, square-free reductions, and rational-sign Sturm data over $\mathbb Q(\vartheta)$ isolate the least positive eigenvalue of the normalized negative generator in \eqref{eq:finitegap}. A separate standard-library checker reconstructs literal Pauli multiplication and the Gibbs root, verifies the local and covariance identities, and verifies the characteristic polynomials using Newton trace identities. These files make the finite computer-assisted claim reproducible; they do not extend the accepted Lean scope.

\begin{table}[ht]
\centering
\caption{Exact scalar-free spectral certificate. Dimensions sum to $63$; the identity supplies the remaining zero mode. Block 3 has 19 dimensions and 13 distinct positive roots. In the DRE7 certificate, singleton Blocks 6 and 7 have bitmasks 21 and 42 for $\zeta_0\zeta_2\zeta_4$ and $\zeta_1\zeta_3\zeta_5$, respectively. The saved Sturm counts isolate the gap in \eqref{eq:finitegap} on the full operator space.}\label{tab:blocks}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Block & 1&2&3&4&5&6&7\\
\midrule
Dimension &15&15&19&6&6&1&1\\
Distinct positive roots &15&15&13&6&6&1&1\\
\bottomrule
\end{tabular}
\end{table}

\section{Reproducibility and formal coverage}\label{app:verification}
The accompanying package separates analytic derivations, exact finite certificates, floating-point diagnostics, and historical formal acceptance. A successful finite checker is evidence for its stated finite identities, not a proof by extrapolation. The main support theorem and primitive constructions are proved in Sections~\ref{sec:support}--\ref{sec:construction}.

\begin{table}[ht]
\centering\small
\caption{Selected finite reproduction routes. Paths are relative to \texttt{support/computation/}. The replay helper uses disposable copies; no dependency installation is performed.}\label{tab:replay}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Claim or identity & Checker and saved input & Requirements and interpretation\\
\midrule
One-jump interpolation & \texttt{DRE3/code/verify\_exact.py}; \texttt{exact\_certificates.json} & Python standard library; 24 exact saved cases.\\
Mixed-range construction & \texttt{DRE8/code/verify\_exact.py}; saved pair and screen certificates & Python standard library; finite exchanged-pair, minor, and degree controls.\\
Three-spin temperature boundary & \texttt{DRE5/code/verify\_family.py}; \texttt{family\_certificate.json} & SymPy; exact parameter-dependent identities and sign controls.\\
Boundary ray and full gap & \texttt{DRE7/code/verify\_certificates.py}; interface, rigidity, gap, and DRE6 dual certificates & Python standard library; literal spin interfaces, full $64$-dimensional generator, characteristic and Sturm checks.\\
\bottomrule
\end{tabularx}
\end{table}

The complete source index identifies the unchanged native derivations behind each result. Detailed accepted formal scope is in \texttt{support/verification/CURRENT\_SCOPE.md}, with original declarations and receipts. Its usable contents and limits are:
\begin{itemize}
\item The historical three-spin formalization establishes the literal Pauli/Jordan--Wigner dictionary, Gibbs-root and selected exterior actions, complete reference real-even screens, covariance/residual identities, a strict positive dual, reduced rate-cone signs, and the actual nonzero stationary strict-KMS boundary witness with common range two.
\item The separately accepted interpolation supplement establishes full row rank, a two-dimensional kernel, full-degree/nonzero-node solutions, and bounded integer selection for the literal system \eqref{eq:pairinterp} under its stated reflection closure. It does not supply the physical support, KMS-completion, or primitivity joins.
\item General arbitrary-noise support necessity, full complex finite-cone necessity, complete boundary-ray rigidity, primitivity and convergence, the full spectral gap, and the varying five-coupling physical classification remain outside that accepted Lean coverage. Nonzeroness of the formal witness is not primitivity.
\end{itemize}
The historical 36-module evidence and five accepted new sources total 41 distinct modules, but were not a combined 41-module cold build. No new Lean compiler run or formal acceptance is claimed here. A conditional continuous-family exclusion and an algebraic curvature-sign check retain their original physical-identification assumptions; neither is promoted to an unconditional varying-model theorem.

The paper's scientific claims outside this formal subset rest on the displayed analytic proofs and specified exact certificates. Their lack of Lean coverage is not, by itself, a missing mathematical argument. The retained deferred-findings note records branches not developed in this article.

\bibliographystyle{unsrtnat}
\bibliography{c155_references}

\begin{thebibliography}{16}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Johnson et~al.(2016)Johnson, Ticozzi, and Viola]{johnson2016}
Peter~D. Johnson, Francesco Ticozzi, and Lorenza Viola.
\newblock General fixed points of quasi-local frustration-free quantum
  semigroups: From invariance to stabilization.
\newblock \emph{Quantum Information and Computation}, 16\penalty0
  (7--8):\penalty0 657--699, 2016.
\newblock \doi{10.26421/QIC16.7-8-5}.
\newblock URL \url{https://arxiv.org/abs/1506.07756v2}.

\bibitem[Fagnola and Umanit\`a(2010)]{fagnola2010}
Franco Fagnola and Veronica Umanit\`a.
\newblock Generators of {KMS} symmetric markov semigroups on
  {$\mathcal{B}(h)$}: Symmetry and quantum detailed balance.
\newblock \emph{Communications in Mathematical Physics}, 298:\penalty0
  523--547, 2010.
\newblock \doi{10.1007/s00220-010-1011-1}.
\newblock URL \url{https://arxiv.org/abs/0908.0967v1}.

\bibitem[Ding et~al.(2025)Ding, Li, and Lin]{ding2025}
Zhiyan Ding, Bowen Li, and Lin Lin.
\newblock Efficient quantum {Gibbs} samplers with {Kubo--Martin--Schwinger}
  detailed balance condition.
\newblock \emph{Communications in Mathematical Physics}, 406:\penalty0 67,
  2025.
\newblock \doi{10.1007/s00220-025-05235-3}.
\newblock URL \url{https://arxiv.org/abs/2404.05998v5}.

\bibitem[Chen et~al.(2025{\natexlab{a}})Chen, Kastoryano, and
  Gily{\'e}n]{chen2025}
Chi-Fang Chen, Michael~J. Kastoryano, and Andr{\'a}s Gily{\'e}n.
\newblock An efficient and exact noncommutative quantum {Gibbs} sampler,
  2025{\natexlab{a}}.
\newblock URL \url{https://arxiv.org/abs/2311.09207v2}.
\newblock Version 2, 14 October 2025.

\bibitem[Chen et~al.(2025{\natexlab{b}})Chen, Kastoryano, Brand{\~a}o, and
  Gily{\'e}n]{chen_nature2025}
Chi-Fang Chen, Michael Kastoryano, Fernando G. S.~L. Brand{\~a}o, and
  Andr{\'a}s Gily{\'e}n.
\newblock Efficient quantum thermal simulation.
\newblock \emph{Nature}, 646:\penalty0 561--566, 2025{\natexlab{b}}.
\newblock \doi{10.1038/s41586-025-09583-x}.
\newblock URL \url{https://doi.org/10.1038/s41586-025-09583-x}.

\bibitem[Hahn et~al.(2026)Hahn, Sweke, Deshpande, and Shtanko]{hahn2026}
Dominik Hahn, Ryan Sweke, Abhinav Deshpande, and Oles Shtanko.
\newblock Efficient quantum {Gibbs} sampling with local circuits.
\newblock \emph{PRX Quantum}, 7:\penalty0 020314, 2026.
\newblock \doi{10.1103/m5zb-z4nn}.
\newblock URL \url{https://arxiv.org/abs/2506.04321v2}.
\newblock Relevant text read in arXiv:2506.04321v2, 13 May 2026.

\bibitem[Carlen et~al.(2025)Carlen, Huse, and Lebowitz]{carlen2025}
Eric~A. Carlen, David~A. Huse, and Joel~L. Lebowitz.
\newblock Stationary states of boundary-driven quantum systems: Some exact
  results.
\newblock \emph{Physical Review A}, 111:\penalty0 012210, 2025.
\newblock \doi{10.1103/PhysRevA.111.012210}.
\newblock URL \url{https://arxiv.org/abs/2408.06887v2}.

\bibitem[Mbeng et~al.(2024)Mbeng, Russomanno, and Santoro]{mbeng2024}
G.~B. Mbeng, A.~Russomanno, and G.~E. Santoro.
\newblock The quantum {Ising} chain for beginners, 2024.
\newblock URL \url{https://arxiv.org/abs/2009.09208v2}.
\newblock Version 2, 19 June 2024.

\bibitem[Schwarz(1970)]{schwarz1970}
Binyamin Schwarz.
\newblock Totally positive differential systems.
\newblock \emph{Pacific Journal of Mathematics}, 32\penalty0 (1):\penalty0
  203--229, 1970.
\newblock \doi{10.2140/pjm.1970.32.203}.
\newblock URL \url{https://msp.org/pjm/1970/32-1/pjm-v32-n1-p20-s.pdf}.

\bibitem[Baratchart et~al.(1995)Baratchart, Saff, and
  Wielonsky]{baratchart1995}
Laurent Baratchart, Edward~B. Saff, and Franck Wielonsky.
\newblock Rational interpolation of the exponential function.
\newblock \emph{Canadian Journal of Mathematics}, 47\penalty0 (6):\penalty0
  1121--1147, 1995.
\newblock \doi{10.4153/CJM-1995-058-6}.
\newblock URL \url{https://www.i2m.univ-amu.fr/perso/franck.wielonsky/6.pdf}.

\bibitem[Bardet et~al.(2022)Bardet, Capel, and Rouz{\'e}]{bardet2022}
Ivan Bardet, {\'A}ngela Capel, and Cambyse Rouz{\'e}.
\newblock Approximate tensorization of the relative entropy for noncommuting
  conditional expectations.
\newblock \emph{Annales Henri Poincar{\'e}}, 23:\penalty0 101--140, 2022.
\newblock \doi{10.1007/s00023-021-01088-3}.
\newblock URL
  \url{https://link.springer.com/article/10.1007/s00023-021-01088-3}.

\bibitem[Prosen(2008)]{prosen2008}
Toma{\v z} Prosen.
\newblock Third quantization: A general method to solve master equations for
  quadratic open {Fermi} systems.
\newblock \emph{New Journal of Physics}, 10:\penalty0 043026, 2008.
\newblock \doi{10.1088/1367-2630/10/4/043026}.
\newblock URL \url{https://arxiv.org/abs/0801.1257v3}.

\bibitem[Bergamaschi and Chen(2026)]{bergamaschi2025}
Thiago Bergamaschi and Chi-Fang Chen.
\newblock Fast mixing of quantum spin chains at all temperatures, 2026.
\newblock URL \url{https://arxiv.org/abs/2510.08533v2}.
\newblock Version 2, 23 January 2026.

\bibitem[Christandl et~al.(2004)Christandl, Datta, Ekert, and
  Landahl]{christandl2004}
Matthias Christandl, Nilanjana Datta, Artur Ekert, and Andrew~J. Landahl.
\newblock Perfect state transfer in quantum spin networks.
\newblock \emph{Physical Review Letters}, 92:\penalty0 187902, 2004.
\newblock \doi{10.1103/PhysRevLett.92.187902}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0309131v2}.

\bibitem[Kim(2026)]{kim2026}
Leeseok Kim.
\newblock Rapid mixing of quantum spin chains at any finite temperature, 2026.
\newblock URL \url{https://arxiv.org/abs/2610.01190v1}.
\newblock Version 1, 1 October 2026.

\bibitem[Chen et~al.(2026)Chen, Ding, and Lu]{chen_ding_lu2026}
Hongrui Chen, Zhiyan Ding, and Jianfeng Lu.
\newblock Size-independent logarithmic {Sobolev} inequalities for quantum
  {Gibbs} samplers, 2026.
\newblock URL \url{https://arxiv.org/abs/2610.31571v1}.
\newblock Version 1, 22 October 2026.

\end{thebibliography}
\clearpage
\onecolumn
\section*{Formal verification update (24 December 2026)}
This dated update extends the formal-verification record of manuscript v0.4. The theorem numbering and mathematical claims are unchanged. The evidence section and Appendix~\ref{app:verification} describe the earlier verification record. References to a pending archive identifier describe that preparation stage. This is a revision of \href{https://hexagonmath.org/2612.03982v1}{Hexagon Math 2612.03982}.

\paragraph{Local Lean verification.}
Four original v0.4 statements passed local Lean checks: the minimum over primitive samplers of the maximum least physical jump-hull width, attained by a one-jump sampler; the bound $r+R\geq N+1$ for a nonscalar jump of least hull width $r$ in a range-$R$ representation; attainment along the admissible frontier by thermally exchanged jumps with the stated centered covariance rank; and the centered covariance rank lower bound of two on the unequal frontier $r<R$.

These statements retain the strict KMS-symmetric model for the connected open Ising chain with nonzero fields and bonds and finite nonzero inverse temperature. The four statements have local Lean evidence. Other manuscript results retain the evidence described in the original edition.

\end{document}